\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=25mm,top=25mm,bottom=24mm,headheight=22pt,headsep=6mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,titlesec}
\definecolor{ink}{HTML}{172F44}
\definecolor{sea}{HTML}{006867}
\definecolor{slate}{HTML}{526778}
\usepackage[unicode,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Axel Hu (sponsor)},pdftitle={Fractional entropy powers and uniform bounds on discrete entropy increments}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{slate!35}\leaders\hrule height .4pt\hfill}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\textcolor{sea}{\thesubsection}}{.55em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[\,]
\titlespacing*{\section}{0pt}{3ex plus .8ex minus .6ex}{1.35ex}
\titlespacing*{\subsection}{0pt}{2.3ex plus .5ex minus .35ex}{1ex}
\titlespacing*{\paragraph}{0pt}{1.8ex plus .4ex minus .2ex}{.5em}
\allowdisplaybreaks[1]
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\researchdisclosure}{This research, the writing and the formal proofs used extensive AI assistance. Codex prepared this version from the two preprints identified in the final section. That section specifies the scope of the Lean verification.}
\newcommand{\paperopening}{%
  \title{\vspace{-9mm}\color{ink}\bfseries Fractional entropy powers and uniform bounds\\[2pt]on discrete entropy increments}
  \author{\normalsize Sponsored by Axel Hu\thanks{\researchdisclosure}}
  \date{\small December 2026}
  \maketitle\vspace{-5mm}}
\usepackage{tikz}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\Var}{Var}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\trp}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\one}{\mathbf 1}
\newcommand{\scost}{\mathcal E}
\begin{document}
\paperopening

\begin{abstract}
How much entropy does one more independent copy add to a sum?
For a nonconstant discrete law of finite entropy on a torsion-free
abelian group, let $H_n$ denote the entropy of its $n$-fold
convolution. We prove that $H_{n+1}-H_n$ exceeds
$\frac12\log(1+1/n)$ times
$1-\min\{e^{-H_n},64e^{-2H_n}\}$ at every order.
The two bounds come from fractional packing inequalities for
partial sums of independent, possibly different inputs.
The power $(e^H-1)^2$ is fractionally superadditive, with an
exact equality criterion. For $e^{2H}$ the additive error is
at most $64(\Lambda-1)$ when the total packing weight
$\Lambda$ is at least one. An example with unequal inputs shows
that the order of this error is necessary at arbitrarily large
entropy. We treat countable supports without moment assumptions.
Both inequalities follow from a conditional variance bound for
convolution factors, first by comparing Gaussian scores across
scales and then by tracking a matrix of conditional Hermite moments.
\end{abstract}

\section{Two powers for discrete sums}

We use natural logarithms. Put
\[
                 \mathcal N(X)=(e^{H(X)}-1)^2
\]
for a discrete random variable of finite Shannon entropy.
Let $X_1,\ldots,X_N$ be independent such variables in a
torsion-free abelian group and write
\[
 Y_A=\sum_{i\in A}X_i,\qquad Y=Y_{[N]},\qquad
 H_A=H(Y_A),\qquad H=H(Y).
\]
A fractional packing consists of weights $\lambda_A\ge0$ on the
nonempty subsets of $[N]$ satisfying
$\sum_{A\ni i}\lambda_A\le1$ for every $i$.
Write $\Lambda=\sum_A\lambda_A$.

\begin{theorem}\label{thm:packing}
For every fractional packing,
\begin{equation}\label{eq:power}
                    \sum_A\lambda_A\mathcal N(Y_A)\le\mathcal N(Y).
\end{equation}
Suppose $H>0$. Equality holds precisely when the sets with
$\lambda_A H_A>0$ have total weight one and each contains
every index of a nonconstant summand.
\end{theorem}

\begin{theorem}\label{thm:main}
Every such packing with $\Lambda\ge1$ satisfies
\begin{equation}\label{eq:plain}
              \sum_A\lambda_A e^{2H_A}
              \le e^{2H}+64(\Lambda-1).
\end{equation}
The inequality is strict if $\Lambda>1$.
\end{theorem}

For two inputs the second theorem bounds the additive deficit by
an absolute constant regardless of the difference between their
entropies. In \cref{sec:example} we give single-deletion packings
of $n+1$ inputs for which the deficit exceeds $\Lambda-1=1/n$ at
arbitrarily large total entropy, uniformly in $n$. Those examples
use different input laws. They leave both the optimal constant
and the best rate for identical input laws open.

For comparison, \cref{thm:packing} alone gives, even when $\Lambda<1$,
\begin{equation}\label{eq:unshifted}
    \sum_A\lambda_A e^{2H_A-2H}\le 1+(\Lambda-1)e^{-H}.
\end{equation}
For $S=e^H>1$, $z=e^{H_A}$, use the identity
\[
 S+\frac{S}{S-1}(z-1)^2-z^2=\frac{(S-z)^2}{S-1}
\]
and sum. The case $S=1$ is immediate. The factor $\Lambda-1$
in \eqref{eq:unshifted} is relevant for the family of all
single deletions, for which $\Lambda-1=1/(N-1)$.

\subsection{Increments at every order}

\begin{corollary}\label{cor:iid}
Let $S_n$ be a sum of $n$ independent copies of $X$ and put
$H_n=H(S_n)$, $h_n=\frac12\log(1+1/n)$.
The sequence $(e^{2H_n}-64)/n$ is strictly increasing.
If $X$ is nonconstant, then $(e^{H_n}-1)/\sqrt n$ is also
strictly increasing and, for every $n\ge1$,
\begin{equation}\label{eq:inc}
   H_{n+1}-H_n>h_n\big(1-\min\{e^{-H_n},64e^{-2H_n}\}\big).
\end{equation}
\end{corollary}

\begin{proof}
Give weight $1/n$ to each single deletion from $n+1$ terms.
By \cref{thm:main},
$e^{2H_{n+1}}>(1+1/n)e^{2H_n}-64/n$. This proves the first
monotonicity assertion. When $64e^{-2H_n}\le1$ apply concavity
of the logarithm between $1$ and $1+1/n$ to get a gain strictly
above $h_n(1-64e^{-2H_n})$. Otherwise use $H_{n+1}\ge H_n$,
which follows by conditioning.

If $X$ is nonconstant, each deletion omits a nonconstant variable
and retains one. Thus \cref{thm:packing} gives the second strict
monotonicity assertion. Taking logarithms gives
\begin{equation}\label{eq:orders}
  H_{n+1}-H_n>h_n+\log\big(1-(1-e^{-h_n})e^{-H_n}\big)
          \ \ge\ h_n(1-e^{-H_n}),
\end{equation}
again by concavity. Combining the two estimates proves \eqref{eq:inc}.
\end{proof}

For $0<\epsilon<1$ a relative loss of at most $\epsilon$
at every order follows as soon as
\[
 H(X)\ge\min\{\log(1/\epsilon),\log 8+\tfrac12\log(1/\epsilon)\}.
\]
Indeed $H_n\ge H(X)$, and more precisely
$e^{H_n}\ge1+\sqrt n(e^{H(X)}-1)$. At small entropy the shift
inside the square gives a positive gain even when the constant
$64$ alone yields none. At $H_n=\log 64$ the two simpler bounds
in \eqref{eq:inc} coincide, as shown in \cref{fig:loss}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=.262cm,font=\small]
 \foreach \j in {3,6,9,12}{
   \draw[slate!20] (0,\j)--(10,\j);
   \node[left,text=slate] at (0,\j) {\j};
 }
 \draw[->,ink] (0,0)--(10.6,0) node[right] {$x$};
 \draw[->,ink] (0,0)--(0,15) node[above] {$-\log_2\delta$};
 \draw[slate,densely dotted] (6,0)--(6,6);
 \foreach \i in {0,2,4,6,8,10}{
  \draw[ink] (\i,0)--(\i,-.35);
  \node[below,text=slate] at (\i,-.24) {\i};
 }
 \draw[slate,thick,dashed] (3,0)--(6,6) (6,6)--(10,10);
 \draw[sea,line width=1.45pt] (0,0)--(6,6)--(10,14);
 \fill[ink] (6,6) circle (2pt);
 \node[anchor=east,fill=white,text=sea,inner sep=2pt] at (3.9,5.2)
     {$\delta=e^{-H_n}$};
 \node[anchor=east,fill=white,text=sea,inner sep=2pt] at (8.4,12.2)
     {$\delta=64e^{-2H_n}$};
 \node[anchor=west,fill=white,text=slate,inner sep=2pt] at (6.45,4.2)
     {$H_n=\log 64$};
\end{tikzpicture}
\caption{For a lower bound $h_n(1-\delta)$ on the gain, a higher
line gives a smaller loss. The horizontal coordinate is
$x=H_n/\log 2$. The solid line takes the better of the two
estimates in \eqref{eq:inc}. Only $\delta\le1$ is shown.}
\label{fig:loss}
\end{figure}

\subsection{Context}
The entropy power inequality and its extensions to normalized sums
and to families of partial sums concern differential entropy.
Our starting points on the continuous side are the
entropy monotonicity theorem of Artstein, Ball, Barthe and Naor
\cite{ABBN}, the projection and variance-drop argument of
Madiman and Barron \cite{MB}, and fractional superadditivity
as studied by Madiman and Ghassemi \cite{MG}.

Tao \cite{Tao} proved the asymptotic half-bit gain on doubling
in torsion-free groups and asked for the higher-order increments.
Liu \cite[Theorem~1.2 and Remark~1.3]{Liu} obtained the sharp
asymptotic increment at every fixed order for finitely supported
laws. For two independent summands, Gavalakis, Goh and
Kontoyiannis \cite{GGK} studied the high-entropy regime, and
Wang \cite[Theorem~1.1]{Wang} obtained the half-bit bound with an
explicit error.

El Fartass, Gavalakis and Kontoyiannis
\cite[Theorem~3.7]{EFGK} obtained estimates for families of
partial sums on $\mathbb Z^d$ under regularity and extension
hypotheses. Their dimensional gain can be larger than that in
a result uniform over all torsion-free groups.

The public summary of Mergen \cite{Mergen} reports a two-summand
logarithmic deficit $O((1+y)e^{-2y})$ in the smaller input
entropy $y$, and an all-order estimate with error $\eta/n$ above
an input entropy threshold $\exp(C/\eta^2)$.
We use none of these estimates.

The location of the shift matters. For example, $e^{2H}-1$
fails to be superadditive even for two identically distributed
Bernoulli variables with small parameter $p$. If $H_1,H_2$
are the entropies at orders one and two, then
$H_2=2H_1-2p(1-p)\log2$ by conditioning on the sum. Hence
$e^{2H_2}-1-2(e^{2H_1}-1)=-4p\log2+o(p)$.
For a uniform law on a nontrivial finite subgroup, even
\eqref{eq:power} with two singleton sets fails. Some restriction
on the group is essential.

\section{A common variance condition}\label{sec:variance}

Let $Y$ have a countable law of finite entropy $H$ in a torsion-free
abelian group. For each $j$ in a finite set $J$, suppose that
\[
                Y\ \stackrel{\rm law}=\ Z_j+R_j,
                    \qquad Z_j\ \text{independent of }R_j .
\]
The pairs may live on different probability spaces. Their
individual entropies are at most $H$ by conditioning. Given
weights $w_j\ge0$, suppose that for all bounded real functions $g$,
\begin{equation}\label{eq:variance}
  \sum_j w_j\Var\big(\E[g(Z_j+R_j)\mid Z_j]\big)
                     \le\Var(g(Y)).
\end{equation}
Truncation extends this condition to $g\in L^2$ of the law of $Y$.

\begin{theorem}\label{thm:factors}
Under \eqref{eq:variance},
\begin{equation}\label{eq:factor-power}
             \sum_j w_j\mathcal N(Z_j)\le\mathcal N(Y).
\end{equation}
If $H>0$, equality holds exactly when the indices with
$w_j H(Z_j)>0$ have total weight one and $R_j$ is constant
at every such index.
\end{theorem}

For the second comparison put $m=H$, $a_j=H(Z_j)$, $S=e^m$
and $z_j=e^{a_j}$. For $z\ge1$ define
\begin{equation}\label{eq:splice}
 \Phi_c(z)=(z-1)^2-\frac{(z-c)_+^2}{c}
      =\begin{cases}
               (z-1)^2,&z\le c,\\
               (1-1/c)(z^2-c),&z\ge c .
        \end{cases}
\end{equation}
Our proof combines two differential inequalities for the
same quantity. The transition between the two expressions
in \eqref{eq:splice} occurs where their derivatives agree.

\begin{theorem}\label{thm:general}
Under \eqref{eq:variance}, for every $c\ge63$,
\begin{equation}\label{eq:combined}
                \sum_j w_j\Phi_c(z_j)\le\Phi_c(S).
\end{equation}
If $c>63$ and $m>0$, equality holds exactly when the indices
with $w_ja_j>0$ have total weight one and $R_j$ is constant
at every such index.
\end{theorem}

\begin{corollary}\label{cor:correction}
If $S>1$, put $T=\min(S,63)$, $W=\sum_j w_j$. Then
\begin{equation}\label{eq:adaptive}
 \sum_j w_j\left(z_j^2+\frac{(T-z_j)_+^2}{T-1}\right)
              \le S^2+T(W-1).
\end{equation}
The same conclusion holds with $63$ replaced by any $c>63$,
with strict inequality for $W>1$ if all $a_j>0$.
\end{corollary}
\begin{proof}
For $S\ge c$, multiply \eqref{eq:combined} by $c/(c-1)$ and
use
\[
     \frac{c}{c-1}\Phi_c(z)=z^2-c+\frac{(c-z)_+^2}{c-1}.
\]
For $1<S<c$, we have $\Phi_c(z)=\Phi_S(z)$ throughout
$[1,S]$, so the same calculation applies with $S$ in place
of $c$. The equality condition gives strictness as stated.
\end{proof}

\begin{proof}[Deduction of \cref{thm:packing,thm:main}]
Take $Z_A=Y_A$ and $R_A=Y-Y_A$. Conditioning on $Z_A$
can be replaced by conditioning on the individual inputs indexed
by $A$, since the remaining inputs are independent of them.
Write $P_i$ for integration in $X_i$ alone. Expand
$\prod_i(P_i+(\mathrm{Id}-P_i))g(Y)$ into orthogonal terms,
indexed by the set $I$ on which $\mathrm{Id}-P_i$ is used.
The projections commute. The constant term disappears in the
variance, and conditioning on $A$ retains precisely the terms
with $I\subseteq A$. For each nonempty $I$ their multiplicity
$\sum_{A\supseteq I}\lambda_A$ is at most one.
This proves \eqref{eq:variance}. \Cref{thm:factors} gives
\cref{thm:packing} including equality, since a sum of independent
inputs is constant precisely when all its inputs are constant.
For \cref{thm:main}, assume $\Lambda\ge1$.
Drop the nonnegative correction in \eqref{eq:adaptive} and
use $T\le63<64$. If $H=0$ the claim follows from $H_A=0$.
\end{proof}

\paragraph{Plan of proof.}
The proof of \cref{thm:factors} uses \eqref{eq:variance}
after fixing a common Gaussian noise. Each factor can test
the sum at a different correlation with a second Gaussian.
This yields an inequality between whole intervals of score
values. We begin with the real-variable calculation that
turns these intervals into a bound on entropy.

The proof of \cref{thm:general} uses the same Gaussian channel.
We associate a matrix to a single factor and introduce a
parameter $s$ penalizing the part of an observation that varies
with the signal at fixed noise. We prove a differential inequality
for the integral of the resulting least-squares error. The finite
matrix size will have no effect on any of the estimates.
Only at the end do we use a common test for all decompositions.

\section{An interval estimate}\label{sec:level}

For $0\le y<1$ write $O(y)=y/(1-y)$. For a continuous
$f\colon\R\to[0,1)$ and $h\ge0$ define $T_hf$ by
\begin{equation}\label{eq:window}
 O(T_hf(t))=
 \max_{0\le u\le h}e^{2\min(u,h-u)}O(f(t+u)).
\end{equation}
This function is continuous by compactness of the parameter
interval.

\begin{lemma}\label{lem:level}
Suppose $m=\int_{\R}f<\infty$ and $f$ tends to zero at both
ends of the line. Then
\begin{equation}\label{eq:level}
             \int_{\R}T_hf\ \ge\ \log(1+e^h(e^m-1)).
\end{equation}
The inequality is strict if $h,m>0$ and $f$ is $C^1$.
\end{lemma}

\begin{proof}
Only $h,m>0$ need consideration. Put $a=e^h$, $b=\max f$
and $k=a/(1+(a-1)b)$. Then $0<b<1$, $k>1$ and $kb<1$.
For $0<y<b$ define
\[
 E_y=\{t:f(t)>y\},\qquad
 d(y)=\frac12\left(h-\log\frac{k(1-y)}{1-ky}\right).
\]
The quotient in the logarithm increases from $k$ to $a$.
In particular $0<d(y)<h/2$. Since the quotient equals
$O(ky)/O(y)$, \eqref{eq:window} gives
\begin{equation}\label{eq:enlarge}
       \{T_hf>ky\}\supset E_y-h/2+[-d(y),d(y)].
\end{equation}
Indeed one can take every $u$ with $|u-h/2|\le d(y)$.
The set $E_y$ is nonempty, open and bounded. Its enlargement
by this interval increases its length by at least $2d(y)$,
just by the intervals outside its infimum and supremum.

Integrate lengths with the change of levels $z=ky$. This gives
\begin{align}
 \int T_hf
 &\ge k m+k\int_0^b\left(h-\log\frac{k(1-y)}{1-ky}\right)\dd y
      \notag\\
 &=k m+k\log(1-b)-\log(1-kb). \label{eq:tangent}
\end{align}
The last evaluation uses $a=k(1-b)/(1-kb)$.
The right side is the tangent to the concave function
$\Phi(m)=\log(1+a(e^m-1))$ at $-\log(1-b)$.
This proves \eqref{eq:level}.

For strictness, suppose equality holds. For almost every
$y\in(0,b)$ the length estimate is then exact.
Write $s_y=\sup E_y$ and $u_y=h/2-d(y)$. At $t_y=s_y-u_y$,
the right endpoint in \eqref{eq:enlarge}, we must have
$T_hf(t_y)=ky$. A larger value would add an open interval
on the right by continuity, and a smaller one is excluded
by $f(s_y)=y$. The function
$u\mapsto e^{2u}O(f(t_y+u))$ thus attains a maximum on
$[0,h/2]$ at the interior point $u_y$. If $f$ is $C^1$,
differentiation gives
\[
                         f'(s_y)=-2y(1-y).
\]
Take such levels tending to $b$. The $s_y$ stay in a compact
set and every limit point maximizes $f$, where the derivative
must vanish. This contradicts $0<b<1$.
\end{proof}

The estimate itself is sharp. If $O(f(t))=c e^{-2|t|}$
with $c>0$, the triangle inequality gives
$O(T_hf(t))=c e^h e^{-2|t+h/2|}$. The two integrals are
$\log(1+c)$ and $\log(1+c e^h)$. This profile has a corner
at its maximum.

\section{Gaussian channels for countable inputs}\label{sec:heat}

We may work on the real line. The supports of $Y$ and the
finitely many factors and remainders generate a countable
torsion-free subgroup. Embed it into $\R$ by adjoining one
generator at a time. Given an embedding of a subgroup $D$,
if no positive multiple of a new generator $z$ belongs to
$D$, send $z$ outside the rational span of the image of $D$.
Otherwise use the image of $nz$ divided by $n$ for the least
positive such $n$. This respects all relations and remains
injective by torsion-freeness. The embedding preserves all
entropies and \eqref{eq:variance}.

\begin{lemma}\label{lem:heat}
Let $Z$ be a countably supported real variable of finite
entropy and let $G$ be an independent standard Gaussian.
Set $W=e^tZ+G$, let $p$ be its density, and define
\[
   C=(\log p)'(W),\qquad M(t)=\E C^2,\qquad F(t)=I(Z;W).
\]
Then $C=-\E[G\mid W]$, $0<M(t)\le1$, and
\[
             F'=1-M,\qquad F(-\infty)=0,\quad F(+\infty)=H(Z).
\]
In addition $M$ is $C^1$ and tends to one at both ends.
\end{lemma}

\begin{proof}
Differentiation of the Gaussian mixture gives the conditional
expectation. In particular $M\le1$, and $M>0$ since the
positive smooth density is integrable and cannot be constant.
Write $m_i=\E[G^i\mid W]$. A second differentiation gives
$(\log p)''(W)=m_2-1-m_1^2$.

First suppose $Z$ has finite support. We have
$\partial_t p=-(wp)'-p''$, with primes here denoting spatial
derivatives in $w$. Since $F$ is the differential entropy of
$W$ less that of $G$, integration by parts gives $F'=1-M$.
Also
\begin{equation}\label{eq:fisherprime}
           M'=-2M+2\E[(m_2-1-m_1^2)^2].
\end{equation}
Indeed the first term of $\partial_t p$ contributes $-2M$
by scaling. For the second put $s=p'/p$ and integrate
$-2sp'''+s^2p''$ to get $2\int s'(p''-sp')=2\int p(s')^2$.
The scores and their derivatives have at most polynomial
growth on compact time intervals by the finite mixture formula.
Gaussian tails justify the differentiations and boundary terms.

For finite support, $F(-\infty)=0$ by dominated convergence.
Nearest-point decoding of the scaled signal has vanishing
error probability as $t\to+\infty$. Conditioning on the error
indicator bounds the remaining conditional entropy by the binary
entropy of the error probability plus that probability times
the log support size. Hence $F(+\infty)=H(Z)$.
At the left endpoint, use $W$ to approximate $G$.
At the right, subtract the nearest possible scaled signal from
$W$. The latter estimator has absolute error at most $2|G|$
and is eventually correct almost surely. Thus
$1-M=\E[(G-\E[G\mid W])^2]$ tends to zero at both ends.

For general $Z$, let $B_n$ be increasing finite-support
events determined by $Z$, of probability $p_n\uparrow1$.
Use a subscript $n$ for the law conditioned on $B_n$.
The chain rule applied to the indicator of $B_n$ gives
\[
 0\le F(t)-p_n F_n(t)
 \le H(\one_{B_n})+(1-p_n)H(Z\mid B_n^c)\longrightarrow0
\]
uniformly in $t$, with the zero-mass term interpreted as zero.
The last limit follows from finite entropy. Also
$p_n H(Z\mid B_n)\to H(Z)$.

For $i=1,2$ let $m_{i,n}$ denote the corresponding conditional
moment given $W$ under the conditioned law. Then
\[
 p_n\E_n|m_{i,n}-m_i|
   =\E\big|\E[\one_{B_n^c}(G^i-m_i)\mid W]\big|
   \le 2\sqrt{1-p_n}\,\|G^i\|_2 .
\]
The equality follows by replacing $\one_{B_n^c}$ by
$-\one_{B_n}$ inside the conditional expectation.
All fixed moments of $m_i$ and $m_{i,n}$ under their respective
laws are uniformly bounded by Jensen. For $m_i$ under the
conditioned law the extra factor in the moment is at most
$1/p_n$. Interpolation therefore gives convergence of the
difference in every fixed finite $L^r(\Prob_n)$, uniformly in
$t$. In the expectations of any fixed polynomial in the $m_i$,
removing the conditioning costs $o(1)$ by Cauchy--Schwarz.
Consequently $M_n$ and the right side of \eqref{eq:fisherprime}
for $M_n$ converge uniformly to their unconditioned counterparts.
This proves both derivative identities and all stated limits
for countable inputs.
\end{proof}

\section{Comparing scores at different scales}\label{sec:powers}

Write $F,M$ for the functions in \hyperref[lem:heat]{Lemma~\ref*{lem:heat}} for $Y$,
and $F_j,M_j$ for those of $Z_j$. Fix a time $t$.
With a standard Gaussian $G$ independent of the inputs,
write $C$ for the score of $e^tY+G$. In computing quantities
for the $j$-th pair use $Y=Z_j+R_j$.
The law of $(C,G)$ is the same for all pairs. Put
\[
\begin{split}
 x&=M(t),\qquad v=x(1-x),\qquad
 \eta=\|\E[C\mid G]+xG\|_2^2,\\
 Q_j&=\|\E[C\mid Z_j,G]-\E[C\mid G]\|_2^2 .
\end{split}
\]
By \hyperref[lem:heat]{Lemma~\ref*{lem:heat}}, $\langle C,G\rangle=-x$.
Consequently $\|\E[C\mid G]\|_2^2=x^2+\eta$. Apply
\eqref{eq:variance} to the score as a function of the signal
for almost every fixed value of $G$, and integrate to get
\begin{equation}\label{eq:budget}
             \sum_j w_j Q_j\le x-(x^2+\eta)=v-\eta.
\end{equation}

\begin{lemma}\label{lem:pair}
For $0<q\le1$ put $m=M_j(t-\tfrac12\log q)$. Then
\begin{equation}\label{eq:sharp}
             qx^2(1-m)\le m(Q_j+q^2\eta).
\end{equation}
\end{lemma}

\begin{proof}
Realize $G=\sqrt q\,B+\sqrt{1-q}\,E$ with two independent
standard Gaussians independent of $(Z_j,R_j)$. Let $U$ be the
score of $W_j=e^tZ_j/\sqrt q+B$. The full observation is
$\sqrt q\,W_j$ plus an independent variable, so
\[
 \langle C,U\rangle=\sqrt q\,x,\qquad
 \langle C,B\rangle=-\sqrt q\,x,\qquad
 \langle U,B\rangle=-m .
\]
Indeed $\E[B\mid G]=\sqrt q\,G$ gives the middle identity.
Also $\E[B\mid W_j]=-U$, and the added variable is independent
of $(B,W_j)$, proving the first.

Write $V=\E[C\mid Z_j,B]$. We claim that
\[
                 \|V+\sqrt q\,xB\|_2^2\le Q_j+q^2\eta .
\]
Since $\E[C\mid Z_j,G,B]=\E[C\mid Z_j,G]$, first condition
on $(Z_j,G)$. The part of this projection with zero conditional
mean given $G$ has squared norm $Q_j$. Projecting it on $(Z_j,B)$
does not increase its norm and leaves zero conditional mean
given $B$, by independence of $Z_j$ from $(B,G)$.
The remaining part after adding $\sqrt q\,xB$ is the projection
of $\E[C\mid G]+xG$ onto $B$. It is orthogonal to the first
part, and its squared norm is at most $q^2\eta$ since the
original function is orthogonal to constants and to $G$.

For this last estimate, projection onto $B$ sends the generating
function $\exp(zG-z^2/2)$ to $\exp(z\sqrt q\,B-qz^2/2)$.
Hence it multiplies Hermite modes of degree $k$ by $q^{k/2}$.
Orthogonality and identical norms follow by taking the expectation
of two generating functions with parameters $z,w$, giving
$\exp(zw)$. Completeness follows since a function orthogonal to
all the modes has zero integral against the generating function
for every complex $z$, by analyticity. At imaginary arguments
this gives Fourier uniqueness. Gaussian exponential moments
justify the analytic calculations by Cauchy--Schwarz.

Now $\|V\|_2^2\le qx^2+q^2\eta+Q_j$, while
$\langle V,U\rangle=\sqrt q\,x$ and $\|U\|_2^2=m$.
Cauchy--Schwarz proves \eqref{eq:sharp}.
\end{proof}

\begin{proposition}\label{prop:choose}
Suppose $w_j>0$, $0<p_j\le1$ and $\sum_j w_jp_j^2=1$.
Writing $\theta_j=w_jp_j^2$ and $H_j=H(Z_j)$, we have
\begin{equation}\label{eq:choose}
          H\ge\sum_j\theta_j\log\left(1+\frac{e^{H_j}-1}{p_j}\right).
\end{equation}
The inequality is strict if some $H_j>0$ has $p_j<1$.
\end{proposition}

\begin{proof}
Put $f_j=1-M_j$, $h_j=-\log p_j$ and $G_j=T_{h_j}f_j$.
For $0\le u\le h_j$ use $q=e^{-2u}$ in \hyperref[lem:pair]{Lemma~\ref*{lem:pair}}. Since
\[
                 e^{2\min(u,h_j-u)}=\min(1/q,q/p_j^2),
\]
we obtain simultaneously over the entire interval
\[
  e^{2\min(u,h_j-u)} O(f_j(t+u))
  \le e^{2\min(u,h_j-u)}\frac{q\eta+Q_j/q}{x^2}
  \le\frac{\eta+Q_j/p_j^2}{x^2}.
\]
Take the maximum separately for each $j$. By convexity of $O$
and \eqref{eq:budget},
\[
 O\Big(\sum_j\theta_jG_j(t)\Big)
 \le\sum_j\theta_j O(G_j(t))
 \le\frac{\eta+\sum_j w_j Q_j}{x^2}
 \le O(1-x).
\]
Thus $1-M(t)\ge\sum_j\theta_j G_j(t)$ pointwise.
All these functions are nonnegative, and the left side
integrates to $H$ by \hyperref[lem:heat]{Lemma~\ref*{lem:heat}}. Integrate and apply
\hyperref[lem:level]{Lemma~\ref*{lem:level}} separately to each $G_j$. The strict case
uses the $C^1$ assertion of \hyperref[lem:heat]{Lemma~\ref*{lem:heat}}.
\end{proof}

\begin{proof}[Proof of \cref{thm:factors}]
If $H=0$ the assertion is immediate. Otherwise retain only
indices with $w_j H_j>0$. Put
$K=(\sum_jw_j(e^{H_j}-1)^2)^{1/2}$. We only have to consider
$K\ge e^H-1$. Take
\[
                      p_j=(e^{H_j}-1)/K .
\]
These parameters belong to $(0,1]$ since $H_j\le H$.
Then \hyperref[prop:choose]{Proposition~\ref*{prop:choose}} gives $H\ge\log(1+K)$, with strict
inequality unless every $p_j=1$. This proves the bound,
and equality requires $H_j=H$ on the retained indices and
$\sum_j w_j=1$ there.

Finally $H-H_j=I(Z_j+R_j;R_j)$. Independence of the sum and
$R_j$ implies that translating the law of $Z_j$ by any two
atoms of $R_j$ gives the same law. A nonzero period is
impossible since the translates of any positive atom by its
integer multiples would be infinitely many distinct atoms
of the same mass. Thus $H_j=H$ exactly when $R_j$ is constant,
which also proves sufficiency.
\end{proof}

\section{A matrix of conditional moments}\label{sec:matrix}

Use the common embedding of \cref{sec:heat}.
Fix a countably supported real variable $Z$
of finite entropy. For $t\in\R$ and an independent standard normal
$G$ put
\[
 U=e^t Z+G,\qquad
 h_i(g)=\mathrm{He}_i(g)/\sqrt{i!},\qquad
 g_i(U)=\E[h_i(G)\mid U].
\]
Here $\mathrm{He}_i$ are the probabilists' Hermite polynomials,
so $\exp(zg-z^2/2)=\sum_{i\ge0} h_i(g)z^i/\sqrt{i!}$.
They give an orthonormal basis for the Gaussian law.
For an integer $d\ge1$ let
\[
 K_{ij}(t)=\E[g_i(U)g_j(U)]\quad(1\le i,j\le d),
 \qquad D=\operatorname{diag}(1,\ldots,d),\qquad e=e_1 .
\]
Vectors use the Euclidean norm. Matrix inequalities are in the
order of quadratic forms. Orthogonal projection gives $0\preceq
K\preceq I$. The first entry is the squared norm of the score,
since $g_1=-p'/p$ for the density $p$ of $U$. In particular
\hyperref[lem:heat]{Lemma~\ref*{lem:heat}} gives
\begin{equation}\label{eq:heat}
   0<K_{11}\le1,\qquad
   \lim_{|t|\to\infty}K_{11}(t)=1,\qquad
   \int_\R (1-K_{11}(t))\dd t=H(Z).
\end{equation}
These statements do not require moments of $Z$.

\begin{lemma}\label{lem:riccati}
The matrix $K$ is continuously differentiable and
\begin{equation}\label{eq:riccati}
              \dot K\succeq-DK-KD+2KDK .
\end{equation}
\end{lemma}
\begin{proof}
First assume finite support. Dots denote time derivatives and
primes spatial derivatives. With $u$ the observation coordinate,
\[
 pg_i=(-1)^i p^{(i)}/\sqrt{i!},\qquad
 \dot p=-(up)'-p'',\qquad
 \partial_t(pg_i)=-(upg_i)'-(pg_i)''-ipg_i .
\]
In the derivative of $\int (pg_i)(pg_j)/p$, the transport
terms integrate to zero. The second derivatives give
$2\int p g_i'g_j'$ by two integrations by parts. Thus
\begin{equation}\label{eq:deriv}
       \dot K_{ij}=-(i+j)K_{ij}+2\E[g_i'(U)g_j'(U)] .
\end{equation}
The differentiations and boundary limits follow from Gaussian
tails for the finite mixture and polynomial bounds on its
conditional moments on compact time intervals.
For $1\le k\le d$, Gaussian integration by parts gives
\[
     \E[g_i'(U) h_{k-1}(G)]
     =\sqrt k\,\E[g_i(U)h_k(G)]=\sqrt k\,K_{ik}.
\]
Project the derivatives onto $h_0(G),\ldots,h_{d-1}(G)$
and apply Bessel's inequality to obtain \eqref{eq:riccati}.

For general $Z$, condition on events $E_n$ determined by $Z$
with finite conditional support and probabilities $p_n\uparrow1$.
Let $g_{i,n}$ be the corresponding conditional moment and
$\E_n$ the conditioned expectation. For any fixed $i$,
\[
 p_n\E_n|g_{i,n}(U)-g_i(U)|
 =\E\big|\E[\one_{E_n^c}(h_i(G)-g_i(U))\mid U]\big|
 \le 2\sqrt{1-p_n}.
\]
All fixed moments of $g_{i,n}(U)$ under $\E_n$ and of $g_i(U)$
under $\E$ are bounded uniformly in time by conditional Jensen.
For $g_i(U)$ under $\E_n$ the bound acquires at most a factor
$1/p_n$. Interpolation and H\"older's inequality therefore give
uniform convergence of expectations of fixed polynomials in the
conditional moments, since removing the conditioning on the
limiting variables costs $o(1)$ by Cauchy--Schwarz.
For each finite truncation substitute
$g'_{i,n}=g_{1,n}g_{i,n}-\sqrt{i+1}\,g_{i+1,n}$ in
\eqref{eq:deriv}. Taking expectations of the resulting
polynomials with indices up to $d+1$ gives uniform convergence
for both $K$ and the right side of \eqref{eq:deriv}. This proves
continuous differentiability and the claimed inequality.
\end{proof}

\subsection{A parameter for the cost of signal dependence}

For $s\ge0$ let $\rho=e^{-2s}$ and put
\begin{equation}\label{eq:A}
   A=A(t,s)=\rho K(I-(1-\rho)K)^{-1},\qquad
   x=e\trp A e,\quad f=1-x,\quad Q=e\trp(A-A^2)e .
\end{equation}
Dependence on $d$ is suppressed. Spectral calculus gives
$0\preceq A\preceq I$ and
\begin{equation}\label{eq:dom}
  0\le Q\le xf,\qquad
  1-K_{11}\le f\le e^{2s}(1-K_{11}).
\end{equation}
In particular $0<x\le1$ and $x\to1$ at both ends. Write
\[
               a(s)=\int_\R f(t,s)\dd t,\qquad
               B=B(s)=\int_\R Q(t,s)\dd t .
\]

\begin{lemma}\label{lem:resolvent}
For each $d$ we have
\begin{equation}\label{eq:change}
 A_t\succeq -DA-AD+2ADA,\qquad
 A_s=-2(A-A^2),\qquad a(0)=H(Z),\qquad a'(s)=2B .
\end{equation}
Let $\Pi_d$ denote projection onto the span of
$h_1(G),\ldots,h_d(G)$ in $L^2(Z,G)$. For centered $F(U)$
of finite second moment define
\[
        \scost_s(F)=\|F(U)\|_2^2+
                    (e^{2s}-1)\|(I-\Pi_d)F(U)\|_2^2 .
\]
Identifying $v\in\R^d$ with $v(G)=\sum_{i=1}^d v_i h_i(G)$,
we have
\begin{equation}\label{eq:sup}
 v\trp A v=\sup_F\left\{2\E[v(G) F(U)]-\scost_s(F)\right\}
           =\sup_{F\ne0}\frac{\E[v(G) F(U)]^2}{\scost_s(F)} .
\end{equation}
\end{lemma}
\begin{proof}
Set $R=(I-(1-\rho)K)^{-1}=I+(\rho^{-1}-1)A$.
Then $A_t=\rho R\dot K R$. Inserting \eqref{eq:riccati}
and using $\rho RK=A$ leaves the coefficient
$2/\rho-2(\rho^{-1}-1)=2$ on $ADA$.
Differentiation in $s$ is scalar on the spectral subspaces
of $K$. Equations \eqref{eq:heat} and \eqref{eq:dom} give
the assertions for $a$ by dominated differentiation.

Let $T$ send $v$ to $\E[v(G)\mid U]$ in the centered space
of square-integrable functions of $U$. Then $T^*T=K$ and the
compression of $\Pi_d$ to this space is $TT^*$.
The cost operator is
$J=e^{2s}I-(e^{2s}-1)TT^*\succeq I$.
Completing the square in the first supremum gives
$v\trp T^*J^{-1}Tv=v\trp A v$ since $JT=T(e^{2s}I-(e^{2s}-1)K)$.
Optimizing over scalar multiples of each test gives the second
supremum.
\end{proof}

\subsection{Averaging over all Gaussian splittings}

Hereafter fix $s$ and write $x(t)=x(t,s)$. Set
\begin{equation}\label{eq:smooth}
             y(t)=\int_0^\infty 2e^{-2u}x(t+u)\dd u .
\end{equation}
Then $0<y\le1$, $y'=2(y-x)$ and $y\to1$ at both ends.

\begin{lemma}\label{lem:lowering}
For all $t,s$ and every matrix size,
\begin{equation}\label{eq:lowering}
                         A(t,s)\preceq y(t)(D+I).
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<q<1$ and write $u=-\tfrac12\log q$.
Take independent standard normal variables $G',B_0$ independent
of $Z$ and set $G=\sqrt q\,G'+\sqrt{1-q}\,B_0$.
For every square-integrable $H=H(Z,G)$ define
\[
    D_\ell H=\E[H h_\ell(B_0)\mid Z,G']-\E[H h_\ell(B_0)],
                         \qquad 0\le\ell<d .
\]
Bessel's inequality at fixed $(Z,G')$, followed by centering,
gives $\sum_\ell\|D_\ell H\|_2^2\le\|H\|_2^2$.
When $H=F(U)$, write $F_\ell(U')=D_\ell H$, where
$U'=e^{t+u}Z+G'$. This is possible since
$U=\sqrt q\, U'+\sqrt{1-q}\,B_0$.
The same family of transformations sends $h_i(G)$ to zero if
$i\le\ell$ and otherwise to
\[
       \binom{i}{\ell}^{1/2} q^{(i-\ell)/2}
                      (1-q)^{\ell/2}h_{i-\ell}(G').
\]
This follows by multiplying Gaussian generating functions.
The term with $i=\ell$ is removed by centering. Thus the
transformed old polynomial projections are admissible competitors
for the new ones. Applying Bessel to the original residual gives
\[
      \sum_{\ell=0}^{d-1}\scost_s^{\,t+u}(F_\ell)
                         \le\scost_s^{\,t}(F),
\]
where the superscripts indicate the observation time.

Put $b_i=\E[h_i(G)F(U)]$. Projecting $G'h_\ell(B_0)$ onto
functions of $G$ and using the same expansion gives
\[
   \E[G' F_\ell(U')]
       =\sqrt{\ell+1}\sqrt q\,(1-q)^{\ell/2} b_{\ell+1}.
\]
The variable $Z$ is independent of the Gaussian pair.
Apply \eqref{eq:sup} at time $t+u$ to each test with $v=e$
and sum to obtain
\[
             \sum_{i=1}^d i q(1-q)^{i-1} b_i^2
                   \le x(t+u)\scost_s^{\,t}(F).
\]
Integrating in $q$ from zero to one gives
$\sum_i b_i^2/(i+1)\le y(t)\scost_s^{\,t}(F)$.
Weighted Cauchy--Schwarz bounds
$(\sum_i v_i b_i)^2$ by $\sum_i(i+1)v_i^2$ times this
left side. Apply \eqref{eq:sup} again.
\end{proof}

\section{A terminal value problem}\label{sec:ode}

The next estimate is uniform over the size of the matrix and
the choice of $s$. Everything in this section takes place at a
fixed $s$. We write $a=a(s)$ and regard primes on $A,x,y$
as time derivatives.

\begin{proposition}\label{prop:main}
We have $2B\ge1-63e^{-2a}$.
\end{proposition}

\subsection{A differential inequality for the first coordinate}

The first entry of \eqref{eq:change} gives
\begin{equation}\label{eq:xder}
    x'/2\ge -x+(Ae)\trp D(Ae)
             \ge xf-2Q\ge -Q .
\end{equation}
Indeed $(Ae)\trp D(Ae)\ge2\|Ae\|^2-x^2$.
Since $x$ has equal limits at the two ends and $Q$ is integrable,
\begin{equation}\label{eq:tv}
                   \int_\R |x'|\le4B .
\end{equation}

Let $L=D+I-2A$. Its first diagonal entry is $2f$. Our estimate
will depend on how far its smallest eigenvalue can fall below
that entry. We have
\begin{equation}\label{eq:gap}
   L\succeq 2(f-\delta)I,\qquad
        \delta=\min\{2y-x,\,2f/3\}.
\end{equation}
In fact \hyperref[lem:lowering]{Lemma~\ref*{lem:lowering}} gives
$L\succeq 2(1-2y)I$ when $y\le1/2$, and for $y>1/2$ the
same bound follows from $L\succeq0$.
Also $L\succeq(2f/3)I$. For a unit vector $w$, decompose
$e$ along $w$ and its orthogonal complement and apply
$(I-A)^{1/2}$. This gives
\[
 \sqrt f\le\sqrt{w\trp(I-A)w}+\sqrt{1-|\ip{w}{e}|^2}
              \le \sqrt{\tfrac32\, w\trp Lw}.
\]
We used $D-I\succeq I-ee\trp$ in the second step.
This proves \eqref{eq:gap}. In particular $0\le\delta\le2f/3$.

\subsection{Integrating backwards}

On an arbitrary interval $[l,r]$ solve the linear equation
\begin{equation}\label{eq:z}
 z'=Lz,\qquad z(r)=-e,\qquad X=(e+z)\trp A(e+z).
\end{equation}
The coefficients are continuous. Differentiating the squared
norm of $z$ and using \eqref{eq:gap} gives
\begin{equation}\label{eq:znorm}
           \|z(l)\|\le\exp\left(-2\int_l^r(f-\delta)\right).
\end{equation}
With $p=A(e+z)$, the key inequality is
\begin{equation}\label{eq:terminal}
          Q+X'/2\ \ge\ z\trp(A-A^2)z+p\trp(D-I)p\ \ge0 .
\end{equation}
To check it, insert the bound on $A_t$ in \eqref{eq:change}
and use $De=e$. The resulting lower bound on the left side is
\[
    x-\|Ae\|^2+\ip{-e+(I-2A)z}{p}+p\trp Dp .
\]
Here $\ip{z-e}{p}=z\trp A z-x$ and
$\|Ae\|^2+2\ip{Az}{p}=\|p\|^2+\|Az\|^2$.
This gives the middle expression in \eqref{eq:terminal}.

Since $X(r)=0$, integration yields
$2B\ge X(l)\ge x(l)-2\|z(l)\|$. Send $l$ to $-\infty$
and $r$ to $+\infty$ in \eqref{eq:znorm}. We obtain
\begin{equation}\label{eq:back}
       \Delta:=1-2B\le2\exp\left(-2a+2\int_\R\delta\right).
\end{equation}
The exponent $2a$ comes from the first entry of $L$.
It remains to bound the integral of $\delta$ by an absolute
constant when $\Delta>0$.

\begin{remark}[A local proof of \eqref{eq:back}]\label{rem:affine}
One can use only affine paths. Put $R'=f-\delta$ and
$w(t)=\exp(2R(r)+2R(l)-4R(t))$. Minimize
\[
 (e+z)\trp A(t)(e+z)+w(t)\|z\|^2+
                    2\int_l^t Q+\epsilon(t-l)
\]
over $[l,r]\times\R^d$ for $\epsilon>0$. A minimum exists since
$w$ has a positive minimum on this interval. At any $(t,z)$ with
$t>l$ move along the line of velocity $(1,L(t)z)$.
By \eqref{eq:terminal} and \eqref{eq:gap} the derivative is
at least $\epsilon$, so the minimum occurs at $l$.
There its value is at least $x(l)-1/w(l)$ by completing
the square, using $\|A(l)e\|\le1$. Comparing with $(r,-e)$
and sending $\epsilon$ to zero gives the same estimate since
$w(r)=1/w(l)$. This argument also explains why no control
of the norm of $D$ enters \eqref{eq:back}.
\end{remark}

\subsection{The cost of averaging}

Put $\phi(v)=\min\{v,2(1-v)/3\}$ for $0\le v\le1$.
We claim that
\begin{equation}\label{eq:med}
 \int_\R\delta\le\int_\R \phi(y)
        \le \int_\R \phi(x)+\tfrac56(\log 2)(1-\Delta).
\end{equation}
To see the first inequality, take in \eqref{eq:gap} the branch
selected by $\phi(y)$. Then
\[
 \delta\le\phi(y)+\alpha(y)y'/2,\qquad
 \alpha(v)=
 \begin{cases}1&v\le 2/5,\\2/3&v>2/5.\end{cases}
\]
The last summand integrates to zero. Indeed $y'=2(y-x)$ is
integrable by \eqref{eq:smooth} and integrability of $1-x$,
and $y$ has equal limits at the two ends.
Apply the chain rule to a piecewise linear primitive of
$\alpha$. At the corner, $y'=0$ almost everywhere on its
level set.

For the second inequality, $\phi(v)-v/6$ is $5/6$-Lipschitz.
Take $c=(\log2)/2$, the median of an exponential variable of
rate two. Both $1-y$ and $1-x$ are integrable with the same integral
by \eqref{eq:smooth} and Tonelli. Thus $y(t)-x(t+c)$ has
integral zero and
\begin{align*}
 \int_\R \phi(y)-\int_\R\phi(x)
 &\le \tfrac56 \int_\R |y(t)-x(t+c)|\dd t\\
 &\le \tfrac56 \int_\R|x'|\int_0^\infty 2e^{-2u}|u-c|\dd u
 \le \tfrac56(\log2)(1-\Delta).
\end{align*}
We used the fundamental theorem of calculus for translations,
\eqref{eq:tv} and the fact that the mean absolute deviation
about this median is $c$.

\subsection{An explicit constant}

Let $b=\min_\R x$. This minimum is positive and is attained
since $x$ is continuous, at most one and tends to one at both
ends. For every nonnegative continuous $g$ on $[b,1]$ we have
\begin{equation}\label{eq:occupation}
 \int_\R g(x)xf
 \le 2\int_\R g(x)Q
 \le \int_b^1 g(v)\dd v+(b-\Delta)\max_{[b,1]}g .
\end{equation}
For the first step use \eqref{eq:xder} and integrate a primitive
of $g$. For the second, the image of $2Q(t)\dd t$ under $x$
dominates Lebesgue measure on $[b,1]$. Indeed, integrate
$2Q\ge -x'$ against any such test up to a point where $x=b$.
The remaining mass is $2B-(1-b)=b-\Delta$.

\begin{proof}[Proof of {\hyperref[prop:main]{Proposition~\ref*{prop:main}}}]
Suppose $\Delta e^{2a}\ge63$. In particular $\Delta>0$.
Using $g(v)=1/v$ in \eqref{eq:occupation} gives
\[
            a\le-\log b+1-\Delta/b,\qquad
            b\le e^{1-a}\le e/\sqrt{63}<2/5 .
\]
Now take $g(v)=\phi(v)/(v(1-v))$, extended at the endpoints.
Its maximum is $5/3$ and $g\ge1$ on $[0,b]$.
Thus
\begin{equation}\label{eq:pent}
 \int_\R \phi(x)\le
       \log(5/3)+\tfrac23\log(5/2)+\tfrac23 b-\tfrac53\Delta .
\end{equation}
Combine \eqref{eq:back}, \eqref{eq:med} and \eqref{eq:pent}.
Using $v=e^{-a}$, $b\le e v$ and $\Delta\ge63v^2$ gives
\[
 \Delta e^{2a}
 \le \tfrac{50}9\sqrt[3]{1250}\ \exp(4v-192v^2)
 <60\exp(1/48)\le60\cdot48/47<63 .
\]
This is a contradiction.
\end{proof}

\subsection{Combining the estimates before integration}

There is a second use of the reciprocal test. When $\Delta>0$,
\[
        a\le-\log b+1-\Delta/b\le-\log\Delta ,
\]
by $\log v\le v-1$ at $v=\Delta/b$. Thus $\Delta\le e^{-a}$
in all cases. Returning to the parameter $s$, \eqref{eq:change}
and \hyperref[prop:main]{Proposition~\ref*{prop:main}} give, for the same finite matrix,
\begin{equation}\label{eq:rates}
      a'(s)\ge\max\{1-e^{-a(s)},1-63e^{-2a(s)}\}.
\end{equation}
Let $z=e^{a(s)}$. Below $c$ the first rate gives
$z'\ge z-1$, and above $c\ge63$ the second gives
$zz'\ge z^2-c$. Consequently
$\frac{\dd}{\dd s}\Phi_c(z)\ge2\Phi_c(z)$, including at
$z=c$ by continuous differentiability. Integrating yields
\begin{equation}\label{eq:63}
      \Phi_c(e^{a(s)})\ge e^{2s}\Phi_c(e^{H(Z)}).
\end{equation}
In particular an initial value below the threshold and an
endpoint above it can use both rates in a single comparison.

\section{From the matrix estimate to the factors}\label{sec:compare}

\subsection{Removing the matrix cutoff}

For fixed $Z,s$, let $a_\infty(s)$ be the limit of $a(s)$
as the matrix size tends to infinity. By \eqref{eq:sup},
\begin{equation}\label{eq:infty}
 a_\infty(s)=\int_\R\inf_F
 \left\{\|G-F(U)\|_2^2+
   (e^{2s}-1)\|F(U)-\E[F(U)\mid G]\|_2^2\right\}\dd t ,
\end{equation}
where $F(U)$ ranges over centered square-integrable tests at
each time. Indeed $f$ at finite size is this infimum with
$\Pi_d F(U)$ in place of the conditional expectation.
For every fixed test the cost decreases to the displayed cost
by completeness of the Hermite polynomials and centering.
Infima in the matrix size and in the test commute.
The integrands are measurable as decreasing limits of continuous
functions, with an integrable majorant in \eqref{eq:dom}.
Thus the limit exists and \eqref{eq:63} holds with $a_\infty(s)$.

\subsection{One family of tests}

Recall $m=H(Y)$ and $a_j=H(Z_j)$. For this comparison we
use the negative of the score from \cref{sec:powers}. Its squared
norm and the conditional variances are unchanged.
Write $C=\E[G\mid e^tY+G]$, where the normal $G$ is independent
of all inputs. Put
\[
      M=\E C^2,\qquad P_0=\|\E[C\mid G]\|_2^2,\qquad
      D_0=P_0-M^2 .
\]
All these depend only on time and the law of $Y$.
Since $\ip C G=M$, we have $M^2\le P_0\le M$.
For each decomposition realize $Y=Z_j+R_j$, put
$U_j=e^tZ_j+G$, and take
\[
   F_j(U_j)=\E[C\mid Z_j,G],\qquad
   Q_j=\|F_j(U_j)-\E[C\mid G]\|_2^2 .
\]
Indeed $F_j$ is a function of $U_j$ by independence of $R_j$
from $(Z_j,G)$. It is centered. Apply \eqref{eq:variance} to the
test defining $C$ at each fixed noise value and integrate:
\begin{equation}\label{eq:hm-budget}
                         \sum_j w_j Q_j\le M-P_0 .
\end{equation}
Here \eqref{eq:variance} extends to square-integrable tests by
truncation. The test is square-integrable for almost every
noise value by Fubini. All quantities are measurable in time,
for instance by the Gaussian mixture formula and integration
over the inputs.

Omit zero weights. For arbitrary $s_j\ge0$ define
\[
     T_j=1-2M+P_0+e^{2s_j}Q_j,\qquad
     I_j=\int_\R T_j(t)\dd t .
\]
This is the cost in \eqref{eq:infty} evaluated at $F_j$, since
$\E[GF_j(U_j)]=M$. It is nonnegative and integrable by
\eqref{eq:heat}, $P_0\le M$ and $w_jQ_j\le M(1-M)$.
Consequently
\begin{equation}\label{eq:shift63}
                \Phi_c(e^{I_j})\ge e^{2s_j}\Phi_c(z_j).
\end{equation}
For any choice with $\sum_j w_j e^{-2s_j}=1$, the same costs
satisfy
\begin{equation}\label{eq:merge}
           \sum_j w_j e^{-2s_j}I_j\le m .
\end{equation}
Indeed by \eqref{eq:hm-budget} the weighted sum of $T_j$ is at
most $1-M$ pointwise.

\subsection{Normalization and equality}

\begin{proof}[Proof of \cref{thm:general}]
Suppose $L=\sum_j w_j\Phi_c(z_j)>\Phi_c(S)$.
Retain only the indices with $w_j\Phi_c(z_j)>0$, which
preserves the variance condition. Take
$e^{-2s_j}=\Phi_c(z_j)/L<1$.
By \eqref{eq:shift63}, $\Phi_c(e^{I_j})\ge L>\Phi_c(S)$.
Thus $I_j>m$ for every retained index, contradicting
\eqref{eq:merge}.

For $c>63$ and $1<S\le63$, all terms in \eqref{eq:combined}
are on the first branch and equality is characterized by
\cref{thm:factors}. For $S>63$ consider
$\Phi_c(z)/\Phi_{63}(z)$ on $(1,\infty)$. The ratio is one up
to $63$ and strictly increasing thereafter. On $(63,c)$ this
follows by differentiating $(z-1)^2/(z^2-63)$, and on
$(c,\infty)$ by differentiating $(z^2-c)/(z^2-63)$.
Therefore equality at $c$ in \eqref{eq:combined} requires
$z_j=S$ whenever $w_ja_j>0$, by the inequality at $63$.
Those weights must then sum to one.
As at the end of the proof of \cref{thm:factors}, the condition
$a_j=m$ means precisely that $R_j$ is constant. The converse
follows by substitution.
\end{proof}

\begin{remark}
This comparison also gives \eqref{eq:combined} with $\Phi_c$
replaced by either $(z^2-64)_+$ or
$\max\{(z-1)^2,z^2-64\}$. Divide by $\Phi_{64}(z)$ for $z>1$.
The first ratio is zero up to $8$, then increases up to $64$
and is constant afterwards. The ratio for $(z-1)^2$ is one
up to $64$ and then increases. Both numerators vanish at $1$.
Thus either replacement follows by multiplying the inequality
at $64$ by the corresponding ratio at $S>1$.
\end{remark}

\section{Consequences}

\paragraph{Simultaneous bounds for all subsets.}
There is a probability vector $\pi$ on $[N]$ such that, writing
$\pi(A)=\sum_{i\in A}\pi_i$,
\begin{equation}\label{eq:vector}
       e^{H_A}-1\le \sqrt{\pi(A)}(e^H-1)
                              \qquad(\emptyset\ne A\subseteq[N]).
\end{equation}
Indeed maximize the left side of \eqref{eq:power} over fractional
packings. The optimum is $\mathcal N(Y)$, by taking the full set.
Finite linear programming duality gives nonnegative vertex weights
of that total mass dominating $\mathcal N(Y_A)$ on every $A$.
Normalize if the total mass is positive. If it vanishes any
probability vector works. Conversely, summing the squares of
\eqref{eq:vector} proves \eqref{eq:power}. The same $\pi$ gives
\[
 e^{2H_A-2H}\le \pi(A)+(1-\pi(A))e^{-H},\qquad
 1-e^{-2I(X_B;Y)}\ge(1-e^{-H})\pi(B),
\]
where $X_B=(X_i)_{i\in B}$. For the second inequality take
$A=[N]\setminus B$, allowing the empty sum to be constant.

\paragraph{Comparing arbitrary orders.}
For $1\le k\le l\le N$ let $P_k$ be the mean of
$\mathcal N(Y_A)$ over all $k$-element subsets. Then
\[
                 \frac{P_k}{k}\le \frac{P_l}{l}.
\]
On each $l$-element subset give its $k$-element subsets weight
$1/\binom{l-1}{k-1}$ and apply \cref{thm:packing}. A uniform
$k$-element subset of a uniform $l$-element subset is uniform
among all $k$-element subsets. This proves the comparison
without accumulating errors between consecutive orders.
For any packing with $\Lambda>1$ and
$\overline H=\sum_A\lambda_A H_A/\Lambda$, convexity gives
\[
       e^H-1\ge\sqrt\Lambda(e^{\overline H}-1),\qquad
       H-\overline H\ge\tfrac12(\log\Lambda)(1-e^{-\overline H}).
\]
The second inequality follows as in \hyperref[cor:iid]{Corollary~\ref*{cor:iid}}.

\paragraph{Sharp normalization.}
For independent copies of any nonconstant $X$ of finite entropy,
\hyperref[cor:iid]{Corollary~\ref*{cor:iid}} implies
$\liminf_n n(H(S_{n+1})-H(S_n))\ge1/2$.
For example, for integer inputs of finite, nonzero variance
the limit is $1/2$. Indeed adding independent uniform noise
on $[0,1]$ to $S_n$ gives a density of differential entropy
$H(S_n)$. The Gaussian maximum entropy bound implies
\[
 H(S_n)\le\tfrac12\log\big(2\pi e(n\Var X+1/12)\big).
\]
Hence the increasing sequence in \hyperref[cor:iid]{Corollary~\ref*{cor:iid}} has a finite
positive limit, so $H(S_n)-\frac12\log n$ converges.
The increments are nonincreasing by data processing, since
they equal the mutual information between a fresh copy and
its sum with $S_n$. For $0<c<1$ the increment at $n$ is
therefore at most
$(H(S_n)-H(S_{\lfloor cn\rfloor}))/(n-\lfloor cn\rfloor)$.
Take the upper limit after multiplication by $n$, then send
$c$ to one. In particular no larger power of $n$ can replace
$\sqrt n$ in the monotonicity assertion.

\paragraph{Maximal correlation.}
For one decomposition $Y=Z+R$ with $H(Z)>0$, define
\[
  \rho^2=\sup_g
   \frac{\Var(\E[g(Y)\mid Z])}{\Var(g(Y))}
\]
over bounded real $g$ with positive variance. This is squared
maximal correlation, by conditional projection and
Cauchy--Schwarz. \Cref{thm:factors} gives
\[
                       \rho\ge\frac{e^{H(Z)}-1}{e^{H(Y)}-1},
\]
strictly if $R$ is nonconstant. Indeed $\rho=0$ would allow
arbitrarily large weight on $Z$, and otherwise we may use
$w=1/\rho^2$. Even this single-factor application can require
weight above one. For independent fair bits $Z,R$, conditional
on $Z+R$ the conditional mean of $Z$ is $(Z+R)/2$.
Since centered functions of $Z$ form a one-dimensional space,
$\rho^2=1/2$ and weight two is admissible.

\section{The order of the deficit}\label{sec:example}

For each integer $n\ge1$ take the packing by single deletions
from $n+1$ independent inputs, each deletion receiving weight $1/n$.
Write
\[
          \mathcal D=\sum_A\lambda_A e^{2H_A}-e^{2H}.
\]
We give examples with $n\mathcal D>1$ uniformly in $n$ at
arbitrarily large $H$. In particular the normalized error
$(\Lambda-1)e^{-2H}$ in the general result cannot be replaced
by a term of smaller order.

The first input is an integer-valued discrete Gaussian $D_\sigma$
with masses proportional to $\exp(-k^2/(2\sigma^2))$.
Set $\epsilon=e^{-10}$ and take for the other inputs independent
$V_i$ with
\[
  \Prob(V_i=1)=\Prob(V_i=-1)=\epsilon/(2n),\qquad
  \Prob(V_i=0)=1-\epsilon/n .
\]
Write $T=\sum_{i=1}^n V_i$ and $Y=D_\sigma+T$.
For any independent integer perturbation $V$ of finite second
moment, nonnegativity of relative entropy with reference law
$D_\sigma$ gives
\[
           H(D_\sigma+V)-H(D_\sigma)\le\E[V^2]/(2\sigma^2),
\]
by symmetry of $D_\sigma$. For each $i$, data processing gives
\[
 H(Y)-H(Y-V_i)
     =I(V_i;Y)
     \le I(V_i;D_\sigma+V_i)
     \le \frac{\epsilon}{2n\sigma^2}.
\]
It follows from $1-e^{-v}\le v$ for $v\ge0$ that
\[
        n\mathcal D\ge e^{2H(T)}
                    -\epsilon e^{2H(Y)}/\sigma^2 .
\]
The same relative entropy comparison with $V=T$ gives
$0\le H(Y)-H(D_\sigma)\le\epsilon/(2\sigma^2)$.
By Riemann sums the normalizing constant of $D_\sigma$ divided
by $\sigma$ tends to $\sqrt{2\pi}$ and
$\E[D_\sigma^2]/\sigma^2\to1$.
Thus $e^{2H(Y)}/\sigma^2\to2\pi e$ uniformly in $n$.

The event of exactly one nonzero $V_i$ has probability at least
$\epsilon(1-\epsilon)$ and forces $T\ne0$.
Also $\Prob(T\ne0)\le\epsilon$. Using the entropy of this last
indicator gives $H(T)\ge\epsilon(1-\epsilon)\log(1/\epsilon)$.
We conclude that
\[
 \liminf_{\sigma\to\infty}\inf_{n\ge1} n\mathcal D
 \ \ge\ 1+\epsilon\big(20(1-\epsilon)-2\pi e\big)>1 .
\]
The growth rate of the best uniform deficit for equal input
laws remains a separate question.

\pdfbookmark[1]{Sources and formal verification}{verification}
\section*{Sources and formal verification}
This article integrates the two preprints \cite{First,Second}.
It gives a single variance hypothesis, a common countable-input
argument for the scalar score and a direct comparison of the
bounds on every convolution increment. The original papers and
the Lean 4 sources are linked below at a fixed revision.

\paragraph{The model.}
Use the support of each input as its label space, the atom masses
as its probabilities and inclusion into the group as its signal
map. The code also permits multiple labels for one signal provided
the label entropy is finite. For unrelated decompositions one
designated pair specifies the sum law. The empty family gives a
trivial bound. The formal comparisons require no moments.

\paragraph{The shifted square.}
The \href{https://github.com/AxelHu/math-research/blob/956af5d780a26c9f90b64de73b09154b075c242b/papers/entropy-increments/Statement.lean}{first
statement file} includes the fractional inequality, the equality
criterion, the unshifted estimate \eqref{eq:unshifted} and the
first-order increment bound. It also includes the convolution
factor version and the maximal correlation bounds.
The formal scalar argument compares primitives using a moving
minimum. The level sets in \cref{sec:level} give a different
proof of the same estimate.

\paragraph{The second estimate.}
The \href{https://github.com/AxelHu/math-research/blob/956af5d780a26c9f90b64de73b09154b075c242b/papers/entropy-second-order/Statement.lean}{second
statement file} includes the piecewise power with its equality
criterion for $c>63$, the quadratic correction, the strict
packing bound for $\Lambda>1$, the increment estimate, the
two alternative powers and the deletion example. The proof of
the example uses a change of measure and an upper bound from a
wider Gaussian. This proves the required uniform lower example
without the Riemann-sum asymptotic used in \cref{sec:example}.

The linear programming argument, the finite-variance asymptotic
and the elementary illustrations in the text are paper arguments.
The two Lean developments give the bounds in \eqref{eq:inc}
separately. Specializing both to the same law and the same $n$
and taking the smaller loss is valid with the displayed hypotheses.
Both use natural logarithms.

\clearpage
\pdfbookmark[1]{References}{refs}

\end{document}